\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=1in,top=0.95in,bottom=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amscd,amssymb,amsthm,xcolor,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{orcidlink}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{\mathrm U}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\HH}{\mathbb H}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\F}{\mathbb F}
\newcommand{\Hc}{H_{\mathrm c}}
\newcommand{\Hb}{H_{\mathrm{cb}}}
\hypersetup{pdftitle={Isotropic lines and the third continuous bounded cohomology of classical groups}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title[Isotropic lines and third bounded cohomology]{Isotropic lines and the third continuous bounded cohomology of classical groups}
\author[Ivan Pavlov]{Ivan Pavlov\,\orcidlink{0009-0007-8035-9871}}
\date{}
\begin{document}
\begin{abstract}
We prove that the comparison map in degree three from continuous bounded
cohomology to continuous cohomology is an isomorphism for indefinite
unitary groups, quaternionic Hermitian and skew-Hermitian groups, real
and complex orthogonal groups, and real and complex symplectic groups.
Using the action on the space of isotropic lines, we reduce injectivity
for a given group to the corresponding group on the orthogonal complement
of a hyperbolic plane. The analytical input is an elementary averaging
estimate showing that an invariant measurable $2$-cochain with bounded
coboundary is automatically bounded whenever a compact subset meets every
orbit of pairwise nonorthogonal triples. Combined with the known results
for special linear groups and real hyperbolic isometry groups, this
establishes degree-three comparison for every connected simple Lie group
of classical type with finite centre.
\end{abstract}
\maketitle

For a Lie group $G$, let $c_G^k\colon\Hb^k(G)\to\Hc^k(G)$ denote the
comparison map from continuous bounded cohomology to continuous
cohomology, with trivial real coefficients and without passing to reduced
cohomology. In his 2006 ICM address \cite[Problem~A]{ICM}, Monod asked
whether $c_G^k$ is always an isomorphism for connected semisimple Lie
groups with finite centre. Very recently, Kupers, Rudenko and Sierra
\cite{KRS} showed that this fails in general, exhibiting a counterexample
for $\SL_3(\C)$ in degree five. We resolve the question in degree three
for every connected simple Lie group of classical type with finite centre.

\begin{theorem}\label{main}
For each group $G$ in the table below, the comparison map
$c_G^3\colon\Hb^3(G)\to\Hc^3(G)$ is an isomorphism, with common value
given in the last column:
\[
\begin{array}{lll}
\toprule
G & \text{Range} & \Hb^3(G)\cong\Hc^3(G)\\
\midrule
\SU(p,q),\ \Sp(p,q) & p,q\ge1 & 0\\
\SO^*(2n) & n\ge2 & 0\\
\SO_0(p,q) & p\ge q\ge 2 & 0\\
\SO_m(\C) & m\ge5 & \R\\
\Sp_{2r}(\R) & r\ge1 & 0\\
\Sp_{2r}(\C) & r\ge1 & \R\\
\bottomrule
\end{array}
\]
Consequently, $c_G^3$ is an isomorphism for every connected simple Lie
group of classical type with finite centre.
\end{theorem}

Here $\Sp(p,q)$ denotes the isometry group of a quaternionic Hermitian
space of signature $(p,q)$, whereas the subscript in $\Sp_{2r}$ indicates
the matrix size. Theorem~\ref{main} settles in particular the cases of
$\SU(2,2)$, $\SO_0(4,3)$, and $\Sp(n,1)$ ($n\ge2$), whose injectivity was
listed as open in \cite[Tables~1 and~2]{Blatz}, and therefore yields the
vanishing of $\Hb^3(\SO_0(4,2))$ for the finite central quotient
$\SO_0(4,2)$ of $\SU(2,2)$. For the even complex orthogonal groups
$\SO_{2r}(\C)$, our proof does not rely on the step in
\cite[Lemma~6.13]{Dcomplex} discussed in \cite[Remark~2.5.12]{Blatz}.
The argument also recovers several previously known families in a unified
way, including $\SU(n,1)$ (proved for $n=1$ in \cite{BM2} and for $n\ge2$
in \cite{BS}), the real symplectic groups \cite{Blatz}, and the complex
groups of types B and C \cite{Dcomplex}.

Our approach combines two ideas: the inductive use of isotropic lines
from \cite{Blatz} and the role of compact triple configurations from
\cite{BS}. Because the stabilizer of an isotropic line is generally
nonamenable, we cannot work solely on the boundary $X$; instead, we
compare two double complexes built from $G$ and $X$, following
\cite{MonInf,KRS}. In our earlier paper \cite{Pavlov}, we used alternating
double complexes on projective space to prove degree-four comparison for
$\SL_n(\R)$ and $\SL_n(\C)$. Here we use all cochains on isotropic lines.
For degree-three injectivity we need only the first two columns of the
double complexes together with an
$L^\infty$-bound for measurable $2$-cochains on triples of points in $X$.

The paper is organized as follows. In Section~\ref{sec:bound} we establish
the averaging estimate (Lemma~\ref{bound}) that upgrades a measurable
invariant primitive on triples to a bounded one. Section~\ref{criterion}
sets up the bounded and measurable double complexes and derives our
degree-three injectivity criterion (Proposition~\ref{crit}). In
Section~\ref{geometry} we verify the required geometric hypotheses on the
space of isotropic lines for each classical family, and in
Section~\ref{induction} we analyse the stabilizers to perform the
induction (Proposition~\ref{step}) and complete the proof of
Theorem~\ref{main}. Finally, Section~\ref{planes} presents an alternative,
induction-free proof for $\SU(2,2)$ using maximal isotropic planes, where
transverse triples form only three orbits and the averaging estimate is
not needed.

\section{Bounding a measurable primitive}\label{sec:bound}

Let $G$ be a second countable Lie group acting smoothly on a compact
manifold $X$ equipped with a smooth positive probability measure $\mu$.
Throughout the paper, all functions are real-valued and considered modulo
null sets; we write $L^0$ for the space of equivalence classes of finite
measurable functions. For any function of $(k+1)$ variables in $X$, we
denote by $d$ the standard homogeneous coboundary operator, i.e.\ the
alternating sum of variable deletions starting with sign $+$.

Suppose that $O\subset X^2$ is a conull open $G$-orbit of ordered pairs,
and define the open subset of pairwise generic triples
\[
 T=\{(x_0,x_1,x_2)\in X^3 : (x_i,x_j)\in O \text{ for all } 0\le i<j\le 2\}.
\]
Since $O$ is conull in $X^2$, Fubini's theorem implies that each of the
three coordinate conditions $(x_i,x_j)\in O$ holds $\mu^3$-almost
everywhere, so $T$ is conull in $X^3$.

In \cite{BS}, compactness of the orbit space $G\backslash T$ yields
boundedness for \emph{continuous} invariant functions on $T$. In higher
rank, $G\backslash T$ need not be Hausdorff, and moreover our cochains
are only measurable. The following lemma replaces continuity by the
assumption that $df$ is essentially bounded, requiring only that a
compact subset of $T$ meet every $G$-orbit.

\begin{lemma}\label{bound}
Suppose there is a compact subset $K\subset T$ such that $GK=T$. If
$f\in L^0(X^3)^G$ satisfies $df\in L^\infty(X^4)$, then
$f\in L^\infty(X^3)$.
\end{lemma}

\begin{proof}
Since $T$ is an open subset of the compact manifold $X^3$, it is locally
compact, so we may choose an open neighborhood $V$ of $K$ whose closure
$\overline{V}$ is compact and contained in $T$. Let $B\subset O$ be the
union of the images of $\overline{V}$ under the three pair projections
$(x_0,x_1,x_2)\mapsto (x_i,x_j)$ ($0\le i<j\le 2$); then $B$ is a compact
subset of $O$.

Fix a smooth compactly supported probability measure $\nu$ on $G$ (having
a smooth density with respect to Haar measure). Let $g$ be a random
element of $G$ with law $\nu$, and let $y\in X$ be an independent random
point with law $\mu$. We first claim that there exists a constant $C>0$
such that for every pair $s=(a,b)\in B$ and every Borel set $E\subset X^3$,
\begin{equation}\label{smooth}
 \Pr\big((ga,gb,y)\in E\big)\le C\,\mu^3(E).
\end{equation}
To prove \eqref{smooth}, observe that for each $s\in O$ the orbit map
$G\to O$, $g\mapsto gs$, is smooth, surjective, and left $G$-equivariant,
so it has constant rank; since $G$ is second countable, Sard's theorem
forces this rank to equal $\dim O$, meaning that the orbit map is a
submersion. Consequently, the map $\Phi\colon O\times G\to O\times O$,
$\Phi(s,g)=(s,gs)$, is also a smooth submersion. Choose a smooth
compactly supported cutoff function $\chi\in C_c^\infty(O)$ equal to $1$
on an open neighborhood $U\subset O$ of $B$, and form the compactly
supported smooth measure $\eta=(\chi\,\mu^2|_O)\otimes\nu$ on
$O\times G$. Working in submersion charts and using a finite partition of
unity on $\operatorname{supp}(\eta)$, integration along the fibres of
$\Phi$ shows that the pushforward $\Phi_*\eta$ admits a smooth compactly
supported density $p\in C_c^\infty(O\times O)$ with respect to
$\mu^2|_O\otimes\mu^2|_O$. Testing against products $u(s)h(t)$ with
$u\in C_c(U)$ and $h\in C_c(O)$ yields
\[
 \int_U u(s)\!\left(\int_G h(gs)\,d\nu(g)\right)d\mu^2(s)
 =\int_U u(s)\!\left(\int_O h(t)\,p(s,t)\,d\mu^2(t)\right)d\mu^2(s).
\]
Since both inner integrals are continuous functions of $s\in U$ and
$\mu^2|_U$ has full support, they coincide for every $s\in U$, and in
particular for every $s\in B$. By uniqueness of Radon measures on $O$,
the law of $gs$ has density $p(s,t)$ with respect to $\mu^2|_O$, whence
$\Pr(gs\in A)\le C\,\mu^2(A)$ for every Borel set $A\subset X^2$, where
$C=\sup_{O\times O}p<\infty$. Since $y$ is independent of $g$ with law
$\mu$, Tonelli's theorem gives \eqref{smooth} for every Borel
$E\subset X^3$.

Now choose a real-valued Borel representative of $f$. Because $f$ is
finite $\mu^3$-almost everywhere, $\mu^3(\{|f|>M\})\to 0$ as
$M\to\infty$, so we can fix $M>0$ large enough that
$3C\,\mu^3(\{|f|>M\})<1$. For every $x=(x_0,x_1,x_2)\in V$, each pair
$(x_i,x_j)$ with $i<j$ lies in $B$, so \eqref{smooth} and a union bound
give
\begin{align*}
 \Pr\big(\max_{0\le i<j\le 2} |f(gx_i,gx_j,y)| \le M\big)
 &\ge 1 - \sum_{0\le i<j\le 2} \Pr\big(|f(gx_i,gx_j,y)|>M\big)\\
 &\ge 1 - 3C\,\mu^3(\{|f|>M\}) > 0.
\end{align*}
On the other hand, because the smooth action of each fixed $g\in G$ is
nonsingular for $\mu^3$ (and hence for $\mu^4=\mu^3\otimes\mu$),
$G$-invariance of the function class $f$ and the definition of
$\|df\|_\infty$ imply that for every fixed $g\in G$, the relations
\[
 f(gx_0,gx_1,gx_2)=f(x) \qquad\text{and}\qquad
 |df(gx_0,gx_1,gx_2,y)|\le \|df\|_\infty
\]
hold for almost every $(x,y)\in V\times X$. Since $(x,g)\mapsto f(gx)$
and $(x,g,y)\mapsto df(gx,y)$ are jointly Borel measurable, Fubini's
theorem implies that for $\mu^3$-almost every $x\in V$, both relations
hold with probability $1$ in $(g,y)$. For any such $x\in V$, intersecting
this full-probability event with the positive-probability event above
produces a pair $(g,y)$ for which
\[
 f(x)=f(gx_0,gx_1,gx_2)
 =f(gx_1,gx_2,y)-f(gx_0,gx_2,y)+f(gx_0,gx_1,y)-df(gx_0,gx_1,gx_2,y),
\]
and hence $|f(x)|\le 3M+\|df\|_\infty$.

Finally, since $GK=T$ and $K\subset V$, the open sets $\{gV : g\in G\}$
cover $T$. As $T$ is a subspace of the second countable manifold $X^3$,
it is Lindel\"of, so countably many translates $g_n V$ cover $T$. By
$G$-invariance of $f$ and nonsingularity of each $g_n$, the bound
$|f|\le 3M+\|df\|_\infty$ holds almost everywhere on each $g_n V$, hence
almost everywhere on $T$, and therefore almost everywhere on $X^3$.
\end{proof}

\section{A comparison criterion in degree three}\label{criterion}

Keep the setup of Section~\ref{sec:bound}, and assume in addition that
$X=G/P$ is a homogeneous $G$-space (with $P$ closed in $G$), and let
$L\subset G$ be the stabilizer of a base pair in the conull open orbit
$O\subset X^2$. For $s\in\{0,\infty\}$, we consider the first-quadrant
double complexes
\[
 A_s^{i,j}=L^s(G^{j+1}\times X^{i+1})^G,\qquad i,j\ge0,
\]
equipped with the horizontal differential $d$ (deleting $X$-variables),
the vertical differential $\delta$ (deleting $G$-variables), and the
total differential $D=d+(-1)^i\delta$ on $A_s^{i,j}$. We work with all
cochains rather than imposing alternation; invariants are taken for the
diagonal left action of $G$ on function classes.

We recall two standard facts about these double complexes, following
\cite[\S2]{KRS} and \cite[\S\S2,4]{MonInf}, and include short
self-contained proofs to keep track of measure-theoretic subtleties.

\smallskip
\noindent\emph{Total cohomology.}
The inclusion of double complexes $A_\infty\hookrightarrow A_0$ induces
the comparison map $c_G^*\colon\Hb^*(G)\to\Hc^*(G)$ on total cohomology.
To see this, augment each row $j\ge 0$ on the left by
$A_s^{-1,j}=L^s(G^{j+1})^G$. In degree $i\ge -1$, change variables by
translating all remaining coordinates by $g_0^{-1}$, where $g_0$ is the
first group variable. This diffeomorphism transforms the diagonal
$G$-action into left translation on $g_0$ alone. Now any measurable
function $f(g_0,z)$ invariant modulo null sets under left translations of
$g_0$ satisfies $f(hg_0,z)=f(g_0,z)$ for almost every $(h,g_0,z)$ by
Fubini's theorem; applying the measure-class-preserving diffeomorphism
$(h,g_0,z)\mapsto(hg_0,g_0,z)$ shows that $f$ is essentially independent
of $g_0$. Thus taking $G$-invariants simply drops $g_0$ and identifies
the $j$-th augmented row with
\[
 0\longrightarrow L^s(G^j)\longrightarrow L^s(G^j\times X)
 \longrightarrow L^s(G^j\times X^2)\longrightarrow\cdots,
\]
where the differentials act purely on the $X$-variables. This sequence is
exact: if $c\in L^s(G^j\times X^{i+1})$ ($i\ge 0$) satisfies $dc=0$, then
by Fubini's theorem we may choose a point $y_*\in X$ (depending on $c$)
such that $(dc)(\mathbf{h};y_*,x_0,\dots,x_i)=0$ for almost every
$(\mathbf{h},x_0,\dots,x_i)$ and, when $s=\infty$,
$\|c(\cdot;y_*,\cdot)\|_\infty\le\|c\|_\infty$; inserting $y_*$ as the
first $X$-variable then yields a primitive $h\in L^s(G^j\times X^i)$ with
$dh=c$. Exactness of every augmented row implies that the augmentation
$L^s(G^{\bullet+1})^G\to\mathrm{Tot}^\bullet(A_s)$ is a quasi-isomorphism
commuting with $A_\infty\hookrightarrow A_0$.
Finally, the natural inclusions of cochain complexes form a commutative square
\[
\begin{CD}
 C_b(G^{\bullet+1})^G @>>> C(G^{\bullet+1})^G \\
 @VVV @VVV \\
 L^\infty(G^{\bullet+1})^G @>>> L^0(G^{\bullet+1})^G .
\end{CD}
\]
The vertical maps are quasi-isomorphisms by \cite{MonBook} on the left
and \cite[Theorem~A]{AM} on the right. The top arrow induces $c_G^*$,
so the bottom arrow induces the same comparison map under these
identifications (see also \cite[\S2]{KRS}). Hence $H^*(\mathrm{Tot}\,A_\infty)\to
H^*(\mathrm{Tot}\,A_0)$ is canonically identified with $c_G^*$.

\smallskip
\noindent\emph{Column cohomology.}
In column $i=0$ we have $X=G/P$, while in column $i=1$ restricting from
$X^2$ to the conull open orbit $O\cong G/L$ identifies $A_s^{1,j}$ with
$L^s(G^{j+1}\times G/L)^G$. Because $G$ acts smoothly and transitively on
$X$ and on $O$, the orbit maps $G\to X$ and $G\to O$ are smooth principal
bundles for $H=P$ and $H=L$, respectively, so the quotient smooth measure
classes on $G/P$ and $G/L$ agree with $\mu$ and $\mu^2|_O$. In both
columns ($H=P$ for $i=0$ and $H=L$ for $i=1$), the vertical cochain
complex $A_s^{i,\bullet}$ identifies with $L^s(G^{\bullet+1})^H$ via
\begin{equation}\label{ind}
 \phi\longmapsto
 \big[(\mathbf g,tH)\longmapsto \phi(t^{-1}\mathbf g)\big].
\end{equation}
Indeed, lifting the $G/H$-coordinate to $t\in G$ identifies
$L^s(G^{j+1}\times G/H)^G$ with functions on $G^{j+1}\times G$ that are
diagonally left $G$-invariant and right $H$-invariant in $t$ (in local
product charts $U\times H$ of the principal $H$-bundle $G\to G/H$, one
drops the $H$-variable by the same Fubini argument as above, without ever
evaluating $\phi$ on chosen representatives). Normalizing the group
variables by $t^{-1}$ drops $t$ by left $G$-invariance and turns right
$H$-invariance in $t$ into diagonal left $H$-invariance of $\phi$.

These ambient complexes $L^s(G^{\bullet+1})^H$ compute $\Hb^*(H)$ and
$\Hc^*(H)$ compatibly with the comparison map $c_H^*$. To see this
without ever restricting measurable functions to a null subgroup, form
the auxiliary double complex
\[
 B_s^{a,b}=L^s(H^{a+1}\times G^{b+1})^H,\qquad a,b\ge0,
\]
with diagonal left $H$-action, deletions $\delta_H$ and $\delta_G$ in the
two factors, and total differential $\delta_H+(-1)^a\delta_G$. Augmenting
by $L^s(H^{\bullet+1})^H$ along $b=-1$ and by $L^s(G^{\bullet+1})^H$
along $a=-1$ yields two cochain maps into $\mathrm{Tot}^\bullet(B_s)$
that both commute with the inclusion $s=\infty\hookrightarrow s=0$.
Exactness in the $G$-direction follows just as before by normalizing with
the first $H$-variable $h_0$ and inserting a fixed element of $G$ chosen
by Fubini. For exactness in the $H$-direction, cover $H\backslash G$ by
countably many open sets admitting smooth local sections of the principal
$H$-bundle $G\to H\backslash G$ and piece them together on a disjoint
Borel partition to obtain a Borel section $\sigma\colon H\backslash G\to
G$; the resulting Borel isomorphism $(h,y)\mapsto h\sigma(y)$ from
$H\times(H\backslash G)$ to $G$ preserves the smooth measure classes on
each piece. Writing the first $G$-variable as $g_0=h\sigma(Hg_0)$ and
normalizing all remaining variables by $h^{-1}$ drops $h$ by left
$H$-invariance (without affecting the $H$-differential), and inserting a
fixed element of $H$ proves exactness in the $H$-direction. Thus both
augmentations are quasi-isomorphisms. Since $H$ is a closed subgroup of
$G$ (hence locally compact and second countable, even if disconnected),
\cite[Theorem~A]{AM} and \cite{MonBook} identify
$H^*(L^\infty(H^{\bullet+1})^H)\to H^*(L^0(H^{\bullet+1})^H)$ with
$c_H^*$, so $H^*(A_\infty^{i,\bullet})\to H^*(A_0^{i,\bullet})$ computes
$c_P^*$ for $i=0$ and $c_L^*$ for $i=1$.

We can now state our degree-three injectivity criterion.

\begin{proposition}\label{crit}
Let $X=G/P$ satisfy the geometric hypotheses of Lemma~\ref{bound}. Suppose
that
\begin{enumerate}
\item for $P$, comparison is injective in degree three and surjective in
degree two,
\item for $L$, comparison is injective in degree two, and
\item the induced map $d\colon H^1(A_0^{0,\bullet})\to H^1(A_0^{1,\bullet})$
on vertical cohomology is surjective.
\end{enumerate}
Then the degree-three comparison map $c_G^3$ is injective.
\end{proposition}

\begin{proof}
Suppose $\omega\in\mathrm{Tot}^3(A_\infty)$ is a bounded total
$3$-cocycle that becomes exact in $\mathrm{Tot}^3(A_0)$, so that
$\omega=Du$ for some measurable $2$-cochain $u=a+b+c$ with components
$a\in A_0^{0,2}$, $b\in A_0^{1,1}$, and $c\in A_0^{2,0}$. In order of
increasing horizontal degree, the four components of $Du$ are
\[
 \delta a,\qquad da-\delta b,\qquad db+\delta c,\qquad dc,
\]
and all four are essentially bounded. To show that $[\omega]=0$ in
$H^3(\mathrm{Tot}\,A_\infty)$, we are free to modify $u$ by subtracting
bounded $2$-cochains (which alters $\omega$ by a bounded total
coboundary) and by subtracting measurable total coboundaries (which
leaves $\omega$ unchanged). We perform these modifications in three steps
to make $u$ bounded.

\emph{Step 1: Eliminating $a$.}
The $(0,3)$-component $\delta a$ is bounded and vertically exact in
$A_0^{0,\bullet}$. By hypothesis~(1), comparison for $P$ is injective in
degree three, so $\delta a=\delta a_1$ for some bounded
$a_1\in A_\infty^{0,2}$. Subtracting $a_1$ from $u$ replaces $a$ by
$a-a_1$, so we may assume $\delta a=0$. Now $a$ defines a vertical
cohomology class in $H^2(A_0^{0,\bullet})\cong\Hc^2(P)$. By the
degree-two surjectivity in hypothesis~(1), we may subtract a bounded
vertical cocycle $a_2\in A_\infty^{0,2}$ representing the same class,
after which $a=\delta v$ for some $v\in A_0^{0,1}$. Subtracting
$Dv=dv+\delta v$ from $u$ kills $a$ (while modifying $b$).

\emph{Step 2: Eliminating $b$.}
With $a=0$, the $(1,2)$-component of $Du$ is $-\delta b$, so $\delta b$
is bounded and vertically exact in $A_0^{1,\bullet}$. By hypothesis~(2),
comparison for $L$ is injective in degree two, so we may subtract a
bounded cochain in $A_\infty^{1,1}$ to achieve $\delta b=0$. Then $b$
represents a class in $H^1(A_0^{1,\bullet})$. By hypothesis~(3), there
exists a vertically closed $w\in A_0^{0,1}$ such that $[dw]=[b]$ in
$H^1(A_0^{1,\bullet})$. Subtracting $Dw=dw$ leaves $a=0$ and reduces $b$
to a vertical coboundary $\delta z$ for some $z\in A_0^{1,0}$. Since
$z$ has horizontal degree $i=1$, we have $Dz=dz-\delta z$, so adding $Dz$
to $u$ kills $b$ (while modifying $c$).

\emph{Step 3: Bounding $c$.}
Now only $c\in A_0^{2,0}=L^0(G\times X^3)^G$ remains, and both
$\delta c\in L^\infty(G^2\times X^3)^G$ and
$dc\in L^\infty(G\times X^4)^G$ are bounded. Choose a real-valued Borel
representative of $c$. Since $|c(g_1,\mathbf x)-c(g_0,\mathbf x)|\le
\|\delta c\|_\infty$ for almost every $(g_0,g_1,\mathbf x)$, Fubini's
theorem implies that for almost every $\mathbf x\in X^3$, the essential
oscillation of $c(\cdot,\mathbf x)$ on $G$ is at most $\|\delta c\|_\infty$.
Hence the function
\[
 f(\mathbf x)=\operatorname*{ess\,sup}_{g\in G} c(g,\mathbf x)
\]
is finite almost everywhere on $X^3$ and satisfies
$0\le f(\mathbf x)-c(g,\mathbf x)\le \|\delta c\|_\infty$ for almost
every $(g,\mathbf x)\in G\times X^3$.
To check that $f$ is measurable, choose a probability measure $\nu_G$ on
the $\sigma$-compact group $G$ equivalent to Haar measure; then for every
$t\in\R$,
\[
 \{\mathbf x\in X^3 : f(\mathbf x)>t\}
 =\Big\{\mathbf x\in X^3 : \int_G \mathbf{1}_{\{c(g,\mathbf x)>t\}}\,d\nu_G(g)>0\Big\},
\]
which is Borel measurable by Tonelli's theorem. Moreover, $f$ is
$G$-invariant modulo null sets: for each $h\in G$, invariance of $c$ and
Fubini give $c(hg,h\mathbf x)=c(g,\mathbf x)$ for almost every $g$ (for
almost every $\mathbf x$), so left invariance of the Haar measure class
implies $f(h\mathbf x)=f(\mathbf x)$ almost everywhere. Viewing $f$ as a
$g$-independent element of $A_0^{2,0}$, we have
$c-f\in A_\infty^{2,0}$, and therefore
$df=dc-d(c-f)\in L^\infty(X^4)$. Lemma~\ref{bound} then shows that
$f\in L^\infty(X^3)$, whence $c=f+(c-f)\in A_\infty^{2,0}$ is bounded.
This completes the proof.
\end{proof}

\section{Configurations of isotropic lines}\label{geometry}

We now verify the geometric assumptions of Lemma~\ref{bound} for the
action of each classical group on its space of isotropic lines. Let $V$
be a finite-dimensional right vector space over $\F\in\{\R,\C,\HH\}$, and
let $\sigma$ be the identity involution on $\F$ in the bilinear cases
($\F=\R,\C$) and standard conjugation in the sesquilinear cases
($\F=\C,\HH$). Consider a nondegenerate form $h\colon V\times V\to\F$
satisfying
\[
 h(xa,yb)=\sigma(a)\,h(x,y)\,b,\qquad
 h(y,x)=\epsilon\,\sigma(h(x,y)),\qquad \epsilon\in\{1,-1\}.
\]
Let $G$ be the identity component of the isometry group of $(V,h)$.
Assuming that $V$ admits a hyperbolic pair---that is, null vectors
$e,f\in V$ with $h(e,f)=1$---we decompose
\[
 V=e\F\oplus W\oplus f\F,\qquad W=(e\F+f\F)^\perp,
\]
and let $M$ be the identity component of the isometry group of
$(W,h|_W)$, taking $M=\{1\}$ when $W=\{0\}$.

The table below lists the six families of induction steps we will use.
For the unitary family we work with $\U(p,q)$ rather than $\SU(p,q)$,
since both map onto the projective group $\mathrm{PU}(p,q)$ with compact
central kernels ($S^1$ and $\mu_{p+q}$, respectively). Quotienting by a
compact normal subgroup preserves both $\Hc^*$ and $\Hb^*$, compatibly
with comparison, by compact averaging on continuous cochains (for $\Hc^*$)
and \cite[Cor.~8.5.2]{MonBook} (for $\Hb^*$).

\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
$G$ & Form & $M$ & Range of the step\\
\midrule
$\U(p,q)$ & complex Hermitian & $\U(p-1,q-1)$ & $p,q\ge1$\\
$\Sp(p,q)$ & quaternionic Hermitian & $\Sp(p-1,q-1)$ & $p,q\ge1$\\
$\SO^*(2n)$ & quaternionic skew-Hermitian & $\SO^*(2n-4)$ & $n\ge2$\\
$\SO_0(p,q)$ & real symmetric & $\SO_0(p-1,q-1)$ & $p\ge q\ge2,\ p\ge3$\\
$\SO_m(\C)$ & complex symmetric & $\SO_{m-2}(\C)$ & $m\ge5$\\
$\Sp_{2r}(\F)$ & alternating, $\F=\R,\C$ & $\Sp_{2r-2}(\F)$ & $r\ge1$\\
\bottomrule
\end{tabular}
\end{center}

Since the quaternionic skew-Hermitian case is slightly less familiar
(see \cite[\S4.2]{FFM}), we briefly record the linear algebra behind the
third row, where $V=\HH^n$ and $h$ is skew-Hermitian ($\epsilon=-1$,
$\sigma(q)=\bar q$). Any nonzero nondegenerate space contains a vector
with nonzero self-pairing: otherwise expanding $h(x+y,x+y)=0$ would force
$h(x,y)=\overline{h(x,y)}\in\R$ for all $x,y$, contradicting right
$\HH$-linearity and nondegeneracy. Splitting off orthogonal complements of
such vectors diagonalizes $h$. Moreover, every nonzero pure imaginary
quaternion has the form $\bar a i a$ for some $a\in\HH^\times$ (conjugate
$i$ by unit quaternions to hit the unit $2$-sphere of pure imaginary
quaternions, then rescale). Rescaling the orthogonal basis vectors
therefore brings all diagonal entries to $i$. In particular, the
quaternionic skew-Hermitian form is unique up to isometry in each
dimension $n$, and for $n\ge2$ the vector $(1,j,0,\dots,0)$ is null (as
$i+\bar j i j = i-i=0$). In this standard diagonal model $h(x,y)=x^*(iI)y$,
the full isometry group $\SO^*(2n)$ is connected. Indeed, if
$g^*(iI)g=iI$, then taking inverses and multiplying on the left by $g$
and on the right by $g^*$ shows $g(iI)g^*=iI$, so the group is closed
under conjugate transpose. Setting $S=g^*g$, we have
$(iI)^{-1}S(iI)=g^{-1}(g^*)^{-1}=S^{-1}$; by real functional calculus for
the positive definite Hermitian matrix $S$, every real power $S^t$
satisfies $(iI)^{-1}S^t(iI)=S^{-t}$ and therefore preserves the form.
Thus polar decomposition retracts the full isometry group onto the
quaternionic unitary matrices commuting with $iI$, which is precisely the
connected group $\U(n)$.

\subsection*{Isotropic lines and nonorthogonal pairs}
Let $X\subset\mathbb P(V)$ be the space of isotropic right lines in $V$.
We claim that $X$ is a compact smooth real-analytic manifold. For
alternating forms every line is isotropic, so $X=\mathbb P(V)$. In all
other cases, the map $v\mapsto h(v,v)$ sends $V\setminus\{0\}$ into the
real subspace $S=\{z\in\F : z=\epsilon\sigma(z)\}$, and its differential
at $v\ne0$ is
\[
 w\longmapsto h(v,w)+\epsilon\sigma(h(v,w)),
\]
which maps $V$ onto $S$ because $h$ is nondegenerate (for any $z\in S$,
pick $w$ with $h(v,w)=z/2$). At any null vector $v$, this differential
vanishes on the line $v\F$, so its restriction to an affine projective
chart around $[v]$ remains surjective onto $S$. By the real-analytic
implicit function theorem, $X$ is a closed real-analytic submanifold of
$\mathbb P(V)$, hence compact and smooth.

Every nonzero null vector $e$ extends to a hyperbolic pair: choose
$f\in V$ with $h(e,f)=1$ and replace it by
$f'=f-e\,\epsilon h(f,f)/2$ (using $\sigma(h(f,f))=\epsilon h(f,f)$ one
checks directly that $h(e,f')=1$ and $h(f',f')=0$). Likewise, any ordered
pair of nonorthogonal isotropic lines admits null generators with pairing
$1$. Given two hyperbolic pairs, the obvious isometry between the
hyperbolic planes they span extends to all of $V$ because their
orthogonal complements have the same dimension and, in the Hermitian and
real symmetric cases, the same signature (since every hyperbolic plane
has signature $(1,1)$). Thus the full isometry group acts transitively
both on $X$ and on the open set $O\subset X^2$ of nonorthogonal pairs of
isotropic lines.

We claim that the identity component $G$ is already transitive on $X$ and
on $O$. For the real symmetric row ($p\ge3$, $q\ge2$), the complement $W$
has signature $(p-1,q-1)$ with $p-1\ge2$ and $q-1\ge1$, so $W$ contains
both a positive and a negative vector. The reflections in these two
vectors fix the hyperbolic plane $e\R\oplus f\R$ pointwise and generate
the component group of $\mathrm O(p,q)$, as can be seen inside the
maximal compact subgroup $\mathrm O(p)\times\mathrm O(q)$. For the
complex symmetric row ($m\ge5$), $\dim_\C W=m-2\ge3$, so reflection in a
non-null vector of $W$ fixes $e$ and $f$ while reversing the determinant,
correcting the component of $\mathrm O_m(\C)$. All other full isometry
groups in the table are connected (by polar decomposition onto
$\U(p)\times\U(q)$, $\Sp(p)\times\Sp(q)$, $\U(n)$, $\U(r)$, or $\Sp(r)$,
respectively). Hence $G$ itself acts transitively on $X$ and on $O$. In
particular, $X$ is connected, so orthogonality on the connected
real-analytic manifold $X^2$ is a proper real-analytic condition, and its
complement $O$ is a conull open $G$-orbit.

\subsection*{Compactness of triple representatives}
\begin{lemma}\label{triples}
For each row in the table above, there is a compact subset $K\subset T$
such that $GK=T$.
\end{lemma}

\begin{proof}
We first produce a compact subset $K_0\subset T$ meeting every orbit of
the full isometry group. Given a triple in $T$, use transitivity on $O$
to move the first two lines to $[e]$ and $[f]$. Because the third line is
nonorthogonal to both $[e]$ and $[f]$, both of its end coordinates in
$V=e\F\oplus W\oplus f\F$ are nonzero, so it has a unique representative
of the form
\[
 e+u+fb,\qquad u\in W,\quad b\in\F^\times,
\]
and the condition that this vector be null reads
\[
 h(u,u)=-b-\epsilon\sigma(b).
\]
Now let $t=\sqrt{|b|}>0$. The isometry $\operatorname{diag}(t,1,t^{-1})$
fixes $[e]$ and $[f]$ and sends $e+u+fb$ to $et+u+ft^{-1}b$; multiplying
on the right by $t^{-1}$ (which is real and hence central) replaces
$(u,b)$ by $(u/t,b/t^2)$. We may therefore assume that $|b|=1$, which
forces $|h(u,u)|\le 2$.

Equip $W$ with the Euclidean norm $\|\cdot\|$ in a standard orthogonal
basis (or any basis in the alternating case). We now use an isometry of
$W$ (fixing $e$ and $f$) to bound $\|u\|$:
\begin{itemize}
\item If $h(u,u)\ne0$, there is a vector $u'\in W$ lying on a coordinate
axis with $h(u',u')=h(u,u)$ and $\|u'\|=\sqrt{|h(u,u)|}\le\sqrt2$.
Indeed, use a coordinate axis of the same sign as $h(u,u)$ for the signed
diagonal forms (such an axis exists since $h(u,u)$ achieves that sign on
$W$), a complex square root of $h(u,u)$ on the first axis for complex
symmetric forms, and a solution of $\bar a i a=h(u,u)$ (which satisfies
$|a|=\sqrt{|h(u,u)|}$) on the first axis for quaternionic skew-Hermitian
forms. Because $u\F$ and $u'\F$ are isometric nondegenerate lines, their
orthogonal complements in $W$ are isometric (by Sylvester's law of
inertia in the signed cases, and by uniqueness of the form in the complex
symmetric and quaternionic skew-Hermitian cases), so an isometry of $W$
maps $u$ to $u'$.
\item If $u\ne0$ is null (which includes every $u\ne0$ in the alternating
case), fix once and for all a unit null vector $u_0\in W$ (with
$\|u_0\|=1\le\sqrt2$). Extending both $u$ and $u_0$ to hyperbolic pairs
in $W$ and matching their orthogonal complements yields an isometry of
$W$ carrying $u$ to $u_0$.
\item If $u=0$, there is nothing to do.
\end{itemize}
It follows that the set
\[
 K_0=\big\{([e],[f],[e+u+fb]) : |b|=1,\ \|u\|\le\sqrt2,\
            h(u,u)=-b-\epsilon\sigma(b)\big\}
\]
meets every orbit of the full isometry group on $T$. The parameter set
defining $K_0$ is closed and bounded in $W\times\F$, hence compact, and
every triple in $K_0$ has $b\ne0$ and $e$-coordinate $1$, so
$K_0\subset T$ is compact. Finally, since the full isometry group has
finitely many connected components (all preserving $T$), taking the union
of the translates of $K_0$ by a finite set of component representatives
produces a compact subset $K\subset T$ with $GK=T$.
\end{proof}

\section{The stabilizers and the induction}\label{induction}

We now verify the cohomological conditions of Proposition~\ref{crit} for
each step in the table of Section~\ref{geometry}.

\begin{proposition}\label{step}
For each row in the table of Section~\ref{geometry}, injectivity of
$c_M^3$ implies injectivity of $c_G^3$.
\end{proposition}

\begin{proof}
Let $L=\operatorname{Stab}_G([e],[f])$ and $P=\operatorname{Stab}_G([e])$.
Any element of $P$ preserves the flag $e\F\subset (e\F)^\perp=e\F\oplus W$,
so with respect to the decomposition $V=e\F\oplus W\oplus f\F$ it is
upper block triangular. Preservation of $h(e,f)=1$ forces its diagonal
blocks to have the form $\ell(a,m)=\operatorname{diag}(a,m,\sigma(a)^{-1})$,
meaning the right $\F$-linear map sending $e\mapsto ea$, $f\mapsto
f\sigma(a)^{-1}$, and acting as an isometry $m$ on $W$ (since $\sigma$ is
an anti-involution, $\ell(a_1,m_1)\ell(a_2,m_2)=\ell(a_1a_2,m_1m_2)$ and
$\ell(a,m)$ preserves $h$). Thus
\[
 L=\{\ell(a,m)\in G : a\in\F^\times,\ m\text{ an isometry of }W\},
 \qquad P=N\rtimes L,
\]
where $N$ consists of the upper block unitriangular isometries. Indeed,
for any $p\in P$, conjugating $p$ by the one-parameter subgroup
$\ell(e^t,1)\in G$ multiplies the first upper block diagonal by $e^t$ and
the $(e,f)$-entry by $e^{2t}$. Letting $t\to-\infty$ contracts the
strictly upper blocks to zero inside the closed group $G$, so the
diagonal part of $p$ lies in $G$ (hence in $L$), and the same contraction
shows that $N$ is contractible, connected, and has no nontrivial compact
subgroups. Since $N$ is nilpotent (of step at most two), it is amenable.
Writing $A=(\F^\times)^\circ$, the identity component of $L$ is
\[
 L^\circ=A\times M,
\]
and the component groups $L/L^\circ$ and $P/P^\circ\cong L/L^\circ$ are
finite, as the full block diagonal isometry group has finitely many
components.

\smallskip
\noindent\emph{Verification of conditions~(1) and~(2) of Proposition~\ref{crit}.}
We work first on the identity components $P^\circ=N\rtimes L^\circ$ and
$L^\circ$. In bounded cohomology, inflation along the quotient
$P^\circ\to P^\circ/N\cong L^\circ$ is an isomorphism by amenability of
$N$ \cite[Cor.~8.5.2]{MonBook}, so its left inverse---restriction from
$P^\circ$ to $L^\circ$---is an isomorphism in all degrees.

To obtain the corresponding restriction isomorphism in ordinary
continuous cohomology, let $J$ be a maximal compact subgroup of $L^\circ$
and consider the van Est isomorphism
$\Hc^*(H)\cong H^*(\operatorname{Lie}(H),\operatorname{Lie}(J);\R)$ for
connected Lie groups.
We check that $J$ is also maximal compact in $P^\circ$: if
$J\subset J'\subset P^\circ$ is compact, then its image under the
projection $\pi\colon P^\circ\to L^\circ$ is a compact subgroup
containing $J$, hence equals $J$ by maximality, so $J'\cap N$ is a
compact subgroup of $N$ and therefore trivial, giving $J'=J$. Let
$E=\left.\frac{d}{dt}\right|_{t=0}\ell(e^t,1)\in\operatorname{Lie}(L^\circ)$.
Because $e^t\in\R_{>0}$ is central in $\F$, the element $E$ centralizes
$L$ (and in particular $J$), and $\operatorname{ad}(E)$ acts with weight
$1$ on the first upper block diagonal and weight $2$ on the second upper
block diagonal of $\operatorname{Lie}(N)$; thus every weight of
$\operatorname{ad}(E)$ on $\operatorname{Lie}(N)$ lies in $\{1,2\}$
(even when one of the two blocks vanishes, as happens for symmetric forms
or when $W=\{0\}$). On the relative Chevalley--Eilenberg complex
$C^*(\operatorname{Lie}(P^\circ),\operatorname{Lie}(J))$, contraction
$\iota_E$ preserves relative cochains because $J$ fixes $E$, and Cartan's
formula gives
\[
 \mathcal L_E=d_{\rm CE}\iota_E+\iota_E d_{\rm CE}.
\]
Hence every nonzero weight space of $\mathcal L_E$ is contractible. On
the dual $\operatorname{Lie}(N)^*$ all weights of $\mathcal L_E$ lie in
$\{-1,-2\}$, so the zero-weight subcomplex consists precisely of relative
cochains pulled back from $\operatorname{Lie}(L^\circ)$. Thus inflation
(and hence restriction) is an isomorphism $\Hc^*(P^\circ)\cong\Hc^*(L^\circ)$
in all degrees as well.

Next we relate $L^\circ=A\times M$ to $M$. The group
$A=(\F^\times)^\circ$ is the direct product of $\R_{>0}$ with a compact
group ($\{1\}$, $S^1$, or $\Sp(1)$), so $\Hc^1(A)=\R$ and $\Hc^k(A)=0$
for all $k\ge2$. In every row of the table, $M$ is either compact or
connected semisimple modulo a compact centre (this is why the real
orthogonal step excludes $(p,q)=(2,2)$, where $M=\SO_0(1,1)\cong\R_{>0}$
would be a split torus, and why the complex orthogonal step requires
$m\ge5$, excluding $M=\SO_2(\C)\cong\C^\times$). In particular
$\Hc^1(M)=0$. By the K\"unneth formula for ordinary continuous cohomology
and amenability of $A$ \cite[Cor.~8.5.2]{MonBook}, pullback along
$L^\circ\to M$ gives isomorphisms
\[
 \Hc^2(M)\xrightarrow{\;\cong\;}\Hc^2(L^\circ),\qquad
 \Hb^k(M)\xrightarrow{\;\cong\;}\Hb^k(L^\circ)\quad(k\ge0).
\]
In degree two, the comparison map $c_M^2\colon\Hb^2(M)\to\Hc^2(M)$ is an
isomorphism: trivially if $M$ is compact, and by the degree-two
comparison theorem for connected semisimple Lie groups \cite{BM,BIW}
after dividing out the compact centre. Hence $c_{L^\circ}^2$ and
$c_{P^\circ}^2$ are isomorphisms. In degree three, if a class in
$\Hb^3(L^\circ)$ maps to zero in $\Hc^3(L^\circ)$, then its restriction
to $M$ maps to zero in $\Hc^3(M)$ and hence vanishes in $\Hb^3(M)$ by our
hypothesis on $c_M^3$. Because restriction $\Hb^3(L^\circ)\to\Hb^3(M)$
inverts the pullback isomorphism above, the class itself vanishes. Thus
$c_{L^\circ}^3$ and $c_{P^\circ}^3$ are injective.

It remains to pass from $H^\circ$ to $H$ for $H\in\{P,L\}$. Applying the
ambient construction of Section~\ref{criterion} to the closed normal
subgroup $H^\circ\triangleleft H$, the complexes
$L^s(H^{\bullet+1})^{H^\circ}$ ($s=0,\infty$) compute $\Hc^*(H^\circ)$
and $\Hb^*(H^\circ)$ compatibly with comparison. The finite component
group $F=H/H^\circ$ acts on these complexes by diagonal left translation,
with fixed subcomplexes $L^s(H^{\bullet+1})^H$ computing $\Hc^*(H)$ and
$\Hb^*(H)$. Because $F$ is finite, averaging over $F$ is an exact
cochain projection preserving $L^\infty$, yielding
$\Hb^k(H)\cong\Hb^k(H^\circ)^F$ and $\Hc^k(H)\cong\Hc^k(H^\circ)^F$
compatibly with comparison. In particular, degree-two bijectivity and
degree-three injectivity pass immediately from $H^\circ$ to $H$,
establishing conditions~(1) and~(2) of Proposition~\ref{crit}.

\smallskip
\noindent\emph{Verification of condition~(3).}
Since $L/L^\circ$ is finite, restriction of continuous real characters
$\Hc^1(L)\to\Hc^1(L^\circ)$ is injective. From $L^\circ=A\times M$ with
$\Hc^1(M)=0$ we have $\Hc^1(L^\circ)=\R\log|a|$; because the homomorphism
$\ell(a,m)\mapsto\log|a|$ is defined on all of $L$, it follows that
$\Hc^1(L)=\R\log|a|$ is one-dimensional. Under the column identifications
of Section~\ref{criterion}, it therefore suffices to exhibit a class in
$H^1(L^0(G^{\bullet+1})^P)$ whose image under $d$ is nonzero in
$H^1(L^0(G^{\bullet+1})^L)$.

By transitivity of $G$ on $O$, choose an element $w\in G$ interchanging
the two lines $[e]$ and $[f]$, so that $w(e)=fc$ for some fixed
$c\in\F^\times$. Fix a Euclidean norm $\|\cdot\|$ on $V$ satisfying
$\|vq\|=\|v\|\,|q|$ for all $v\in V$ and $q\in\F$, and define
$F(g)=\log\|g^{-1}e\|$ on $G$. If $p\in P$ satisfies $p(e)=ea$, then
$p^{-1}(e)=ea^{-1}$, so
\[
 F(pg)=\log\|g^{-1}p^{-1}e\|=\log\|(g^{-1}e)a^{-1}\|=F(g)-\log|a|.
\]
Hence $\delta F(g_0,g_1)=F(g_1)-F(g_0)$ defines a $P$-invariant
$1$-cocycle in $L^0(G^2)^P$. Under the identification \eqref{ind}, the
base pair $([e],[f])$ corresponds to $(P,wP)$, so the pair projections
$tL\mapsto tP$ and $tL\mapsto twP$ compute $d(\delta F)$ in the ambient
model $L^0(G^2)^L$ as
\[
 d(\delta F)(g_0,g_1)
 =\delta F(w^{-1}g_0,w^{-1}g_1)-\delta F(g_0,g_1)
 =(\delta B)(g_0,g_1),
\]
where $B(g)=F(w^{-1}g)-F(g)$.
For any $\ell(a,m)\in L$, we have $\ell(a,m)^{-1}(w(e))
=\ell(a,m)^{-1}(fc)=f\,\sigma(a)c$; using $|\sigma(a)c|=|\sigma(a)|\,|c|
=|a|\,|c|=|c|\,|a|$ (which holds even over the noncommutative division
ring $\HH$), we obtain
\[
 \|g^{-1}\ell(a,m)^{-1}w(e)\|
 =\|(g^{-1}f)\,\sigma(a)c\|
 =\|g^{-1}f\|\,|c|\,|a|
 =\|g^{-1}(fc)\|\,|a|
 =\|g^{-1}w(e)\|\,|a|.
\]
Therefore $F(w^{-1}\ell(a,m)g)=F(w^{-1}g)+\log|a|$, and subtracting
$F(\ell(a,m)g)=F(g)-\log|a|$ yields
\[
 B(\ell(a,m)g)=B(g)+2\log|a|.
\]
In particular $\delta B\in L^0(G^2)^L$ is $L$-invariant. Its class in
$H^1(L^0(G^{\bullet+1})^L)$ is nonzero: if $\delta B=\delta B_0$ for some
$B_0\in L^0(G)^L$, then $B-B_0$ would be essentially constant by Fubini's
theorem, contradicting the transformation law above for any element
$\ell(a,1)\in L$ with $|a|\ne1$ (for instance $a=2$). This proves that
$d\colon H^1(A_0^{0,\bullet})\to H^1(A_0^{1,\bullet})$ is surjective.
Combining Lemma~\ref{triples} with Proposition~\ref{crit} completes the
proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We first prove injectivity of $c_G^3$ for every group in the table. For
$\U(p,q)$ and $\Sp(p,q)$ ($p,q\ge1$), iterating Proposition~\ref{step}
reduces the indices $(p,q)\mapsto(p-1,q-1)$ until one index vanishes,
terminating at a compact group $\U(|p-q|)$ or $\Sp(|p-q|)$. For
$\SO^*(2n)$ ($n\ge2$), iterating $n\mapsto n-2$ stops at $n=0$ (trivial
group) or $n=1$ ($\SO^*(2)\cong\U(1)$), both compact. For the
alternating rows $\Sp_{2r}(\F)$ ($r\ge1$), iterating $r\mapsto r-1$ stops
at the trivial group. Since every compact group has trivial bounded and
continuous cohomology in positive degrees, this proves injectivity for
these rows, and hence for $\SU(p,q)$ via the projective quotient
$\mathrm{PU}(p,q)$.

For the real orthogonal groups $\SO_0(p,q)$ with $p\ge q\ge2$, the case
$(p,q)=(2,2)$ requires no induction step, while for $p\ge3$ iterating
Proposition~\ref{step} reduces $(p,q)$ until we reach either
$\SO_0(d,1)$ ($d=p-q+1\ge2$) or $\SO_0(2,2)$. Likewise, for the complex
orthogonal groups $\SO_m(\C)$ ($m\ge5$), iterating $m\mapsto m-2$ ends at
$\SO_3(\C)$ (odd $m$) or $\SO_4(\C)$ (even $m$). Passing to the adjoint
quotient (which preserves comparison since the centres are finite), the
groups $\SO_0(d,1)$ ($d\ge2$) are the orientation-preserving isometry
groups of real hyperbolic $d$-space, while
the adjoint groups of $\SO_0(2,2)$, $\SO_3(\C)$, and $\SO_4(\C)$ are
respectively
\[
 \mathrm{PSL}_2(\R)^2,\qquad
 \mathrm{PSL}_2(\C),\qquad
 \mathrm{PSL}_2(\C)^2,
\]
each of which is a product of orientation-preserving isometry groups of
real hyperbolic spaces. All terminal cases therefore have injective
degree-three comparison map by Bucher and Savini
\cite[Theorem~10]{BSprod}, which includes the single-factor case (see
also \cite[Theorem~2.5.2]{Blatz}). For illustration, the chains
\[
 \SO_0(4,3)\longrightarrow\SO_0(3,2)\longrightarrow\SO_0(2,1),
 \qquad
 \SO_8(\C)\longrightarrow\SO_6(\C)\longrightarrow\SO_4(\C)
\]
record successive choices of $M$ in Proposition~\ref{step} (for even
complex orthogonal groups one may alternatively stop at $\SO_6(\C)$ using
the finite covering $\SL_4(\C)\to\SO_6(\C)$ and \cite[Theorem~2]{BBI}).

Next we determine the ordinary continuous cohomology groups in the table
and establish surjectivity. By De la Cruz Mengual
\cite[Theorem~1]{Dordinary}, a connected noncompact simple Lie group with
finite centre has $\Hc^3(G)\cong\R$ when $G$ is of complex type and
$\Hc^3(G)=0$ otherwise. The only nonsimple groups in the table are
$\SO_0(2,2)$ and $\SO^*(4)$, which are locally isomorphic to
$\SL_2(\R)\times\SL_2(\R)$ and $\SU(2)\times\SL_2(\R)$, respectively, so
the K\"unneth formula gives $\Hc^3(G)=0$ for them as well. Thus
surjectivity of $c_G^3$ is automatic for all non-complex rows.

For the complex rows $G_0=\SO_m(\C)$ ($m\ge5$) and $G_0=\Sp_{2r}(\C)$
($r\ge1$), surjectivity follows by restricting the bounded Borel class
$\beta_{\mathrm b}(N)\in\Hb^3(\SL_N(\C))$ \cite{BBI} along the defining
inclusion $G_0\hookrightarrow\SL_N(\C)$ ($N=m$ or $N=2r$). Indeed, for
any complex semisimple Lie group $G$ with maximal compact subgroup $K$,
the compact dual of the symmetric space $G/K$ is the compact Lie group
$K$ itself (viewed as $(K\times K)/\Delta K$), so the van Est isomorphism
identifies $\Hc^*(G)$ naturally with the bi-invariant de Rham cohomology
$H^*_{\mathrm{dR}}(K)\cong(\bigwedge^*\mathfrak k^*)^K$, where
$\mathfrak k=\operatorname{Lie}(K)$. Under the defining inclusion
$G_0\hookrightarrow\SL_N(\C)$, the maximal compact subgroup
$K_0=G_0\cap\SU(N)$ ($\SO(m)$ or $\Sp(r)$) embeds into $\SU(N)$, and the
restriction map $\Hc^3(\SL_N(\C))\to\Hc^3(G_0)$ is simply restriction of
invariant $3$-forms from $\mathfrak{su}(N)$ to $\mathfrak k_0$. Since
$c^3(\beta_{\mathrm b}(N))$ generates the one-dimensional space
$\Hc^3(\SL_N(\C))$ \cite[Theorem~2]{BBI}, it is represented up to a
nonzero scalar by the Cartan $3$-form
\[
 \omega(X,Y,Z)=\operatorname{tr}(X[Y,Z]),\qquad X,Y,Z\in\mathfrak{su}(N),
\]
which is real-valued, alternating, and $\operatorname{Ad}$-invariant. On
$\mathfrak{su}(N)$ the trace pairing satisfies
$\operatorname{tr}(A^2)=-\operatorname{tr}(A^*A)<0$ for every nonzero
$A$, hence is negative definite. Because $\mathfrak k_0$ is non-abelian
(for $\mathfrak{so}(m)$ with $m\ge5$ and $\mathfrak{sp}(r)$ with
$r\ge1$), we may pick $X,Y\in\mathfrak k_0$ with $[X,Y]\ne0$ and obtain
$\omega([X,Y],X,Y)=\operatorname{tr}([X,Y]^2)<0$. Thus the restriction of
$\omega$ to $\mathfrak k_0$ is a nonzero bi-invariant (hence harmonic)
$3$-form on $K_0$, representing a nonzero class in $\Hc^3(G_0)\cong\R$.
Therefore $c_{G_0}^3$ is surjective, completing the proof for the table.

Finally, we deduce the last assertion of Theorem~\ref{main}. Passing to
the adjoint group preserves comparison because the centre is finite, and
compact simple groups have zero cohomology in positive degrees in both
theories. By the classification of noncompact real simple Lie algebras of
classical types A, B, C, and D, every connected noncompact classical
simple Lie group with finite centre is locally isomorphic either to a
group already appearing in the table, or to one of $\SO_0(d,1)$ ($d\ge2$),
$\SL_n(\R)$ ($n\ge2$), $\SL_n(\HH)$ ($n\ge2$), or $\SL_n(\C)$ ($n\ge2$).
For $\SL_n(\C)$ ($n\ge2$, which also covers $\SO_0(3,1)\cong\mathrm{PSL}_2(\C)$),
comparison is an isomorphism in degree three by \cite[Theorem~2]{BBI}.
The remaining groups $\SO_0(d,1)$ ($d\ge2$, $d\ne3$), $\SL_n(\R)$, and
$\SL_n(\HH)$ are of non-complex type, so $\Hc^3=0$ by
\cite[Theorem~1]{Dordinary}, and it suffices to check vanishing of
$\Hb^3$. For $\SO_0(d,1)$ this is covered by \cite[Theorem~10]{BSprod};
for $\SL_n(\R)$ and $\SL_n(\HH)$ it is known by \cite[Cor.~2.5.9]{Blatz}.
For Monod's stability argument \cite{Stable} with the corrected ranges
for general and special linear groups, see \cite[Examples~1.4 and~1.6]{DH}.
In the quaternionic case the stability maps of \cite[Example~1.4]{DH} yield
an injection $\Hb^3(\GL_n(\HH))\hookrightarrow\Hb^3(\GL_2(\HH))$ for all
$n\ge2$; the reduced norm splits off the positive central scalars
$\R_{>0}$ as a direct factor of $\GL_k(\HH)$, so $\Hb^*(\GL_k(\HH))
\cong\Hb^*(\SL_k(\HH))$ by amenability of $\R_{>0}$; and
$\Hb^3(\SL_2(\HH))=0$ via the finite central covering
$\SL_2(\HH)\to\SO_0(5,1)$. This completes the proof.
\end{proof}

\section{A second proof for \texorpdfstring{$\SU(2,2)$}{SU(2,2)} using planes}\label{planes}

For $\SU(2,2)$ one can bypass both the induction on dimension and the
averaging estimate of Lemma~\ref{bound} by letting the group act on
maximal isotropic planes rather than isotropic lines.

As before, it suffices to work with $G=\U(2,2)$, realized as the isometry
group of the Hermitian form $\left(\begin{smallmatrix}0&I\\I&0\end{smallmatrix}\right)$
on $E\oplus F=\C^2\oplus\C^2$. Let $X$ be the space of maximal isotropic
$2$-planes in $\C^4$. In a diagonal model of signature $(2,2)$, maximal
isotropic planes are precisely the graphs of unitary maps $\C^2\to\C^2$,
so $X\cong\U(2)$ is a compact connected smooth real-analytic manifold.
Two planes in $X$ are transverse if they intersect trivially; by
real-analyticity and Witt's theorem, the set $O\subset X^2$ of transverse
pairs is a conull open $G$-orbit. For the base pair $(E,F)$ and the base
point $E$, the stabilizers are respectively
\[
 L=\{\ell(A)=\operatorname{diag}(A,(A^*)^{-1}) : A\in\GL_2(\C)\},
 \qquad
 P=\left\{\begin{pmatrix}I&Z\\0&I\end{pmatrix} : Z^*=-Z\right\}\rtimes L.
\]

A maximal isotropic plane transverse to both $E$ and $F$ is the graph of
an invertible linear map $M\colon E\to F$ satisfying $M^*=-M$, so $M=iH$
for an invertible Hermitian $2\times2$ matrix $H$. Under $\ell(A)\in L$,
this matrix transforms by congruence as $H\mapsto(A^*)^{-1}HA^{-1}$. By
Sylvester's law of inertia, the three possible signatures
$(2,0)$, $(1,1)$, and $(0,2)$ of $H$ determine exactly three open
$G$-orbits in the space $T\subset X^3$ of pairwise transverse triples.
Picking one representative triple from each orbit gives a finite (hence
compact) set $K\subset T$ with $GK=T$, so the geometric hypotheses of
Proposition~\ref{crit} are satisfied. Moreover, on each open orbit every
$G$-invariant measurable function is essentially constant (lift to $G$
via the orbit submersion and apply Fubini's theorem), so every
$f\in L^0(X^3)^G$ takes at most three essential values and is therefore
automatically bounded---giving the conclusion of Lemma~\ref{bound} without
even needing $df\in L^\infty$ or the averaging estimate.

We now check the three cohomological hypotheses of Proposition~\ref{crit}.
The weight argument of Section~\ref{induction} applies verbatim with
$\ell(e^t I)$ acting on the unipotent radical of $P$ with weight $2$, so
$\Hc^*(P)\cong\Hc^*(L)$. Up to the $2$-fold central covering
$\C^\times\times\SL_2(\C)\to\GL_2(\C)$, the group $L$ is a direct product
of $\C^\times$ and $\SL_2(\C)$. Since the compact dual of $\SL_2(\C)$ is
$\SU(2)\cong S^3$ (equivalently, its symmetric space is hyperbolic
three-space, which carries no nonzero invariant $1$- or $2$-forms), we
have $\Hc^1(\SL_2(\C))=\Hc^2(\SL_2(\C))=0$. Combined with
$\Hc^2(\C^\times)=0$, the K\"unneth formula gives
$\Hc^2(P)=\Hc^2(L)=0$, which makes degree-two comparison for $P$
trivially surjective.
The projection $L\to\mathrm{PGL}_2(\C)$ has kernel
$Z(L)\cong\C^\times$. Let $N$ be the unipotent radical of $P$.
The composite $P=N\rtimes L\to L\to\mathrm{PGL}_2(\C)$ has kernel
$N\rtimes Z(L)$. Both kernels are amenable, so
$\Hb^*(P)\cong\Hb^*(L)\cong\Hb^*(\mathrm{PGL}_2(\C))$
\cite[Cor.~8.5.2]{MonBook}. In degree two, Burger--Monod's injectivity
theorem \cite{BM} together with $\Hc^2(\mathrm{PGL}_2(\C))=0$ yields
$\Hb^2(L)=0$, so condition~(2) holds trivially. In degree three,
restricting along the embedded $\SL_2(\C)\subset L\subset P$ induces an
isomorphism $\Hb^3(P)\xrightarrow{\cong}\Hb^3(\SL_2(\C))$ because the
composite $\SL_2(\C)\to P\to\mathrm{PGL}_2(\C)$ is a finite central
covering; since degree-three comparison is injective for $\SL_2(\C)$
\cite{BBI,Blatz}, it is also injective for $P$. (In particular, the
bounded volume class in $\Hb^3(P)$ poses no obstruction.)

Finally, to verify condition~(3), note that
$\Hc^1(L)=\Hc^1(\GL_2(\C))=\R\log|\det A|$ is one-dimensional. The face
computation of Section~\ref{induction} carries over to the second
exterior power $\bigwedge^2\C^4$: replace $e$ by a nonzero vector
$e_0\in\bigwedge^2 E$, take $w=\left(\begin{smallmatrix}0&I\\I&0\end{smallmatrix}\right)\in G$
swapping $E$ and $F$, and set
$F(g)=\log\|(\bigwedge^2 g)^{-1}e_0\|$. Since $\ell(A)$ scales
$\bigwedge^2 E$ by $\det A$ and $\bigwedge^2 F$ by $(\overline{\det A})^{-1}$,
the same computation gives $F(pg)=F(g)-\log|\det A|$ for $p\in P$, and
$B(\ell(A)g)=B(g)+2\log|\det A|$ for $B(g)=F(w^{-1}g)-F(g)$. Thus
$d([\delta F])=[\delta B]$ is nonzero in $H^1(L^0(G^{\bullet+1})^L)$,
proving surjectivity onto the one-dimensional target. Proposition~\ref{crit}
and $\Hc^3(G)=0$ conclude the second proof.

\end{document}